\documentclass[11pt]{article}
\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A constant bound for two-sparse prefix discrepancy},pdfauthor={Zhonghan Wang},pdfsubject={Preprint, version 2.0.1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\TV}{\operatorname{TV}}

\newcommand{\cost}{\mathcal L}

\newcommand{\N}{\mathcal N}

\newcommand{\n}[1]{\left\|#1\right\|}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\epsilon}
\newcommand{\Cstar}{C_{\star}}
\newcommand{\sgn}{\operatorname{sign}}
\newcommand{\dd}{\mathrm d}
\allowdisplaybreaks[1]
\title{A constant bound for two-sparse prefix discrepancy}
\author{\href{https://orcid.org/0009-0005-0318-3804}{Zhonghan Wang}}
\newcommand{\credit}{Zhonghan Wang}
\newcommand{\archiveinfo}{\href{https://doi.org/10.5281/zenodo.25709439}{v2.0.0 and Lean supplement}\quad\href{https://doi.org/10.5281/zenodo.25672851}{v1.0.0}\quad\href{https://github.com/Wangzhonghan311/weighted-edge-prefix/releases/tag/v2.0.0}{v2.0.0 source release}}
\date{28 December 2026 \quad $\cdot$ \quad Version 2.0.1}
\begin{document}
\maketitle
\begin{abstract}
For every prescribed finite sequence of real vectors with at most
two nonzero entries per vector and $\ell_1$ norm at most one, we
prove that a single signing bounds the absolute value of every
coordinate of every prefix by $3\cdot 2^{320}$. The bound is independent
of both dimension and length. For weighted edges with opposite signs
and endpoint magnitudes at most $1/2$, the bound is $2^{320}$.
We prove a stronger inequality for arbitrary real prices on a binary
tree. A finite probability distribution supplies the branching step.
A sequence of radius tests separates charges across rounds, so that
one row motion need not be paid for at every scale. We derive
consequences for two flow-time relaxations by mathematical
reductions outside the formalization. The accompanying Lean~4
development proves the weighted-edge theorem and the general
two-sparse prefix bound.
\end{abstract}

\section{Statements and the tree inequality}\label{s:statement}
Write $e_i$ for coordinate vectors. An edge sequence consists of
\[
 v_t=a_t e_{i_t}-c_t e_{j_t},\qquad i_t\ne j_t,\qquad
 0\le a_t,c_t\le\tfrac12,\quad t=1,\ldots,n.
\]
Both endpoints and weights may vary. Take $m\ge2$ rows and $n\ge1$ columns.
The order is fixed, repetitions are allowed, and the whole sequence
is given in advance.
\begin{theorem}\label{th:main}
Put $\Cstar=2^{320}$. For every edge sequence in every finite
dimension, there is one $\varepsilon\in\{-1,1\}^n$ such that
\[
 \max_{0\le k\le n}\n{\sum_{t\le k}\varepsilon_t v_t}_\infty\le\Cstar .
\]
In particular every coordinate sum on every nonempty contiguous
interval is at most $2\Cstar$ in absolute value, for the same signing.
\end{theorem}
\begin{corollary}\label{cor:two}
Let $E(n)$ and $P_2(n)$ be the worst optimal absolute prefix discrepancy
at length $n$ for edge sequences and for arbitrary real two-sparse
sequences of $\ell_1$ norm at most one, respectively. Then
$E(n)\le P_2(n)\le3E(n)\le3\Cstar$.
\end{corollary}
\begin{proof}
The first inequality is inclusion. Use two lifted basis vectors $f_i,g_i$
per coordinate and the fixed map $Lf_i=2e_i,\ Lg_i=-e_i$.
For each nonzero input $w_t$, choose $\delta_t=\pm1$ so
$\delta_t w_t=a e_i+c e_j$ with $a\ge |c|$.
Then $a\le1,\ |c|\le1/2$. Use the edge
$(a/2)f_i-cg_j$ for $c\ge0$, or $(a/2)f_i-(|c|/2)f_j$ for $c<0$.
A singleton uses $(a/2)f_i-0g_i$, and a zero column may be kept as zero.
Apply $L$ to signed prefixes, using $\n{L}_{\infty\to\infty}=3$ and
multiplying the chosen signs by the preassigned $\delta_t$.
\end{proof}

Corollary~\ref{cor:two} answers the two-sparse question in
\cite[Conjecture 4]{brs} and \cite[Open Question 1]{cs}.
Our route to the bound is a real-price inequality on a binary tree.
We give an explicit constant and a Lean~4 proof.
The lower bound of \cite[Theorem 1]{cs} varies with sparsity.
For other reductions, including a reverse implication from a one-sided
bound and a reduction to equal transfers, see \cite{aftd}. We use
neither reduction. This version supersedes the cube-root logarithmic bound
for weighted edges in the first version of this paper. The analytical ingredients in
Section~\ref{s:static} are adapted from \cite{hol,kl}, with related
adaptive rounding in \cite{sb}. We state the dependencies explicitly
and prove the versions we need. Constants are deliberately loose.

\paragraph{Prices.}
At depth $t$ of a full binary tree, a price is an array on
$\{-1,1\}^t$. The map $\pi$ sums the two children at each parent.
Write $P_s$ for projection to depth $s$ from any deeper depth, including
the identity at depth $s$. Price norms without subscripts are $\ell_1$.
For an arbitrary array $p_{it}$ of real prices on every row and depth,
put $p_{i,n+1}=0$ and set
\begin{align}
 M&=\sum_{i,t}\n{p_{it}-\pi p_{i,t+1}},&
 q_t&=a_t p_{i_t,t}-c_t p_{j_t,t},\nonumber\\
 D_t&=\n{\pi q_t},&
 d_t&=\sum_{|h|=t-1}|q_t(h+)-q_t(h-)|.                 \label{eq:prices}
\end{align}
Let $\kappa=15/8$. Call a depth profitable if $d_t>\kappa D_t$.
The main estimate, stronger than the signing assertion, is
\begin{equation}
                    S:=\sum_{t:\ d_t>\kappa D_t}d_t\le\Cstar M .
                                                               \label{eq:main}
\end{equation}
There is no assumption of positivity or martingale consistency.
The lift above preserves the corresponding $q_t$ up to $\delta_t$
if the lifted prices are $2p_{it}$ on $f_i$ and $-p_{it}$ on $g_i$.
It multiplies $M$ by three.

\paragraph{From prices to one signing.}
Seek states $z_h$ with $z_\varnothing=0$, $\n{z_h}_\infty\le\Cstar$,
and offsets $|s_h|\le\kappa$ satisfying
\[
          z_{h\xi}=z_h+(s_h+\xi)v_t,\qquad t=|h|+1,\quad \xi=\pm1.
\]
The vectors of all right sides minus left sides form a compact convex
set when the variables range over their boxes. Pairing with any $p$,
the minimum equals
\[
 \sum_t\left[\sum_h(q_t(h+)-q_t(h-))-\kappa D_t\right]-\Cstar M.
\]
It is nonpositive by \eqref{eq:main}. Finite-dimensional separation
gives a feasible state tree. Start with unit mass at the root. At each
depth let $\bar s$ be the current mass average of the parent offsets.
Choose the single sign $\varepsilon_t=\sgn(\bar s)$, using $+1$ at zero.
Every parent sends the same fraction $(1+\varepsilon_t-\bar s)/2$ to
its positive child. This lies in $[0,1]$ since $\kappa\le2$.
The mean of the states increases by $\varepsilon_t v_t$. This proves
Theorem~\ref{th:main} once \eqref{eq:main} holds.

In proving \eqref{eq:main} we may swap the two child subtrees at any
parent. Apply each swap to all rows and later arrays. This preserves
$M,d_t,D_t$ and the projection maps up to relabeling. Make every
sibling difference of $q_t$ nonnegative. All depths remain in the
history, including those omitted from a sum.

\paragraph{Organization.}
Section~\ref{s:static} handles a family of fixed terminal prices.
Section~\ref{s:metric} normalizes the original prices and supplies a
metric that increases at each retained observation.
Section~\ref{s:marks} reduces the task to bounding the sum of scales of
marked endpoints. Sections~\ref{s:transfer} and \ref{s:double} give two
geometric estimates for this sum. Section~\ref{s:ranks} constructs the
successive radii. Sections~\ref{s:same} and \ref{s:different} pay the
marks according to the first rounds when their endpoints have small
radii. Section~\ref{s:applications} treats scheduling.
Appendix~\ref{s:joint} compares two ways of paying for the same
price array.

\section{Fixed terminal prices}\label{s:static}
\subsection{A two-child form of the marking argument}
We use the marking argument of \cite[Lemma 3.2]{hol}, with a
predecessor in \cite[Section 3]{kl}. We construct the initial law
on a finite set by taking a difference of two lattice points and
weighting their joint distribution by a product of correlation
windows. This lets us control the cost of deleting any one row.

\begin{lemma}\label{lem:branch}
Let $A_0=1280$. Consider finitely many real linear forms in $k$
variables, including each coordinate, with Euclidean row norms at most
one and a sum of squared entries at most three in each column.
There is a vector $y$ at each leaf of a binary tree of $k$ decisions
on which all forms have magnitude at most $A_0$. At decision $t$,
the coordinate $y_t$ is fixed to $c_h+\xi_t$ with $|c_h|\le3/2$,
where $h$ is the preceding history. Extra depths with no decision can
be inserted.
\end{lemma}
\begin{proof}
We construct a symmetric probability law on a finite set in $\R^k$.
It will have two properties. On its support every form has magnitude
at most $1280$. For each coordinate $i$, the two translates by
$\pm(5/2)e_i$ have total variation distance at most $1/5$. We first
construct this law and then turn it into a binary tree.

\paragraph{A correlation window.}
Put $f(u)=(640-|u|)_+$ and let $\psi(h)$ be the inner product of
$f(\cdot+h)$ and $f$ in $L^2(\R)$ divided by $\n{f}_2^2=2\cdot640^3/3$.
Thus $\psi$ is even, $0\le\psi\le1$, $\psi(0)=1$, and
$\psi(h)=0$ for $|h|\ge1280$. For any finite list $(u_j)$ the matrix
$(\psi(u_i-u_j))_{ij}$ is a Gram matrix. We shall use
\[
 1-\psi(t)^2\le 14t^2/1280^2,\qquad
 \psi(t)^2-\psi(t+h)\psi(t-h)\le90h^2/1280^2 .
\]
Indeed, the squared $L^2$ distance $E(h)$ between the translates at
$0$ and $h$ is at most $(1280+2|h|)h^2$ by the support and the
Lipschitz bound. Since $E(h)\le4E(h/2)$, iteration gives
$E(h)\le1280h^2$. Thus $2(1-\psi(h))=E(h)/\n{f}_2^2\le12h^2/1280^2$.
Write $d_\pm=\psi(t\pm h)-\psi(t)$. Cauchy--Schwarz gives
$d_\pm^2\le 2(1-\psi(h))$. The inner product of
$f(\cdot+t+h)-f(\cdot+t)$ and $f(\cdot+h)-f$, divided by
$\n{f}_2^2$, is $-d_+-d_-$. It is at most $2(1-\psi(h))$.
Expanding the product and using $-d_+d_-\le(d_+^2+d_-^2)/2$
proves the second estimate, even with $24$ in place of $90$.

\paragraph{A finite law and its second moments.}
Index the forms by $r\in R$, with row vectors $a_r$.
For $x,y\in X=\{-59,\ldots,59\}^k$ put $z=5(x-y)/2$,
$B(x)=\prod_j(60-|x_j|)^2$. For $S\subseteq R$ define
\[
 F_S(z)=\prod_{r\in S}\psi(a_r z)^2,\qquad
 Z_S=\sum_{x,y\in X} B(x)B(y)F_S(z).
\]
Normalize these weights by $Z_S>0$ (use $x=y$). Interchanging $x,y$
gives symmetry. For $S=R$ the support condition follows from that of
$\psi$. The matrix indexed by $x,y$ with entries $F_S(5(x-y)/2)$
is positive semidefinite by the Schur product theorem.

For any row $a$ of Euclidean norm at most one,
$\E_S(az)^2\le295^2$. To see this, test this matrix against the vector
with entries $B(x)ax$. The resulting nonnegative cross term shows that
replacing $x-y$ by $x+y$ in the second moment can only increase it.
All mixed terms for $x+y$ vanish by the involution
$(x_i,y_i)\mapsto(-y_i,-x_i)$ in just one of the two coordinates.
It preserves the weights and reverses that summand. The diagonal
terms sum to at most $295^2\sum_i a_i^2$.
Applying the first window inequality under the law for $S\setminus\{r\}$
gives, for $r\in S$,
\[
 1-Z_S/Z_{S\setminus\{r\}}\le14\cdot295^2/1280^2<3/4 .
\]
Deleting a single row therefore increases the mass by a factor at most four.

\paragraph{Translation.}
Write $F=F_R$, $Z=Z_R$, and set
$b(x,y)=\sqrt{B(x)B(y)}\prod_r\psi(a_rz)$.
Fix $i$. We claim
\[
 \sum_{x,y:\,|x_i|<59} b(x+e_i,y)b(x-e_i,y)\ \ge\ (49/50)Z .
\]
We bound the loss from the row factors and the loss from $B$ separately.
For the first, replace $\psi(t)^2$ by $\psi(t+h)\psi(t-h)$ in each
row with $t=a_rz$, $h=5a_{ri}/2$. For nonnegative $u_r,v_r,c_r$ with
$u_r-v_r\le c_r$, we have
$\prod u_r-\prod v_r\le\sum_r c_r\prod_{s\ne r}u_s$.
Indeed, first replace each $v_r$ by $\min(u_r,v_r)$ and telescope.
The product of the shifted box factors is at most the original one.
Thus, using the second window estimate and the deletion bound, the
loss from the rows is at most
\[
 \frac{90(5/2)^2}{1280^2}\sum_r a_{ri}^2 Z_{R\setminus\{r\}}
 \le \frac{90(5/2)^2\cdot3\cdot4}{1280^2}Z\le Z/200 .
\]

For the box loss, fix $t=x_i$. The difference between $(60-|t|)^2$
and the product of the two adjacent tent heights, with exterior
heights zero, is $119$ at zero and $1$ elsewhere. These deficits
sum to $237$. Let $Q$ be the bilinear form of the matrix with entries
$F(5(x-y)/2)$ and put
$g_t(x)=\ind_{\{x_i=t\}}\prod_{j\ne i}(60-|x_j|)^2$.
All $Q(g_t,g_t)$ have one value $D$, since changing this coordinate
in both arguments leaves the difference unchanged. Nonnegativity
of the entries gives
\[
 Z=Q(B,B)\ge D\sum_{t=-59}^{59}(60-|t|)^4\ge17000^2D.
\]
By Cauchy--Schwarz for $Q$, $Q(g_t,B)\le Z/17000$. Summing with
the deficits bounds the box loss by $237Z/17000\le3Z/200$.
Together these estimates prove the claim.

Let $p_+,p_-$ denote the two translated laws of $z$. Each pair of
terms in the claimed overlap corresponds to the same translated
point, by translating the two displaced values of $z$ back towards
each other. Both index maps $(x,y)\mapsto(x\pm e_i,y)$ are injective.
Cauchy--Schwarz within each fiber gives
$\sum_u\sqrt{p_+(u)p_-(u)}\ge49/50$.
Applying Cauchy--Schwarz to the sum and difference of the square
roots gives $\TV(p_+,p_-)\le\sqrt{1-(49/50)^2}<1/5$.

\paragraph{From the law to a tree.}
In reverse coordinate order, take the current mass function including its
previous marks. For every old mark string use the union of the supports of the two translates by $\pm(5/2)e_j$, inserting zero wherever one mass is absent. Sort the two masses at each point. Give half of the larger one
mark 0 and half of the smaller one mark 1. Pointwise sorting contracts
the $\ell_1$ distance between two pairs. The operation commutes with
translations in other coordinates. Thus their translation bounds
persist. The old marks retain their joint law, all coordinate means
remain zero, and the new mark has probability
$p=(1-\TV)/2\ge2/5$ of being 1, where $\TV$ is the distance for the
current translation by $5e_j$, with total variation defined as half the $\ell_1$ distance.

At the root take the joint law after all reverse markings.
Undo the marks in forward order. At each history maintain a law
supported on the positive set at this stage, with the same joint
marginal on all remaining marks as the reference law at this stage.
At a point marked 0 choose a feasible translation back to the
previous positive set, using one fixed tie rule for both
children. At a point marked 1
both translations are feasible. In the two child laws choose the
positive translation with probabilities $1/2\pm1/(5p)$, respectively.
Each child redistributes the entire mass of each input atom,
changing only this coordinate and erasing its mark. Under
each child law the remaining marks have the same joint marginal as
before, and the unprocessed coordinates still have mean zero. Thus the
same $p$ works at every history of this step. The coordinate means
become $c_h\pm1$, with $|c_h|\le(5/2)(1-p)\le3/2$ from mark 0, and are
unchanged thereafter. The final means belong to the convex hull of
the original support. At unused depths simply pass the law to both
children.
\end{proof}

\subsection{Paying for terminal labels}
Suppose a set of profitable depths has representations
\begin{equation}
 q_t=\alpha_t x_t-\beta_t y_t,\quad
 \n{x_t}=\n{y_t}=L,\quad \tfrac1{16}\le\alpha_t,\beta_t\le\tfrac12,
 \qquad L|\alpha_t-\beta_t|\le (23/15)d_t.             \label{eq:local}
\end{equation}
Assign a label to each endpoint. Label $e$ has a single depth-$n$
price $Z_e$ of norm at most $L$. Denote by $E_t$ the price-norm error
in $q_t$ when its endpoints are replaced by the projections of their
labels, and by $w_e$ the largest $d_t$ where the label is used.
\begin{lemma}\label{lem:terminal}
For any such assignment,
\[
                \sum_t d_t\le 2^{62}\left(\sum_e w_e+\sum_t E_t\right).
\]
\end{lemma}
\begin{proof}
Partition by upper scales $b=L2^{-k}$, $k\ge0$, with $b/2<d_t\le b$.
These suffice since $d_t\le L$. Fix one scale. Make separate copies
of each label for the two sides. With $p$ used copies form the matrix
with columns
\[
       C_t=\max(\alpha_t,\beta_t)(e_{\ell(t)}-e_{r(t)})
\]
in their original order. Here $\ell(t),r(t)$ are the two copies at
depth $t$. In this proof matrix norms are Euclidean operator norms.

Put $\sigma=1/(4A_0)$. Call a column bad if it has no representation
by strictly later columns with coefficient norm at most $\sigma$.
There are at most $2^{40}p$ bad columns. To see this, keep only the bad
columns, then remove their scalar factors. For the resulting incidence
columns any representation by later retained columns still needs norm
greater than $\sigma/8$, since restoring the weights costs at most a
factor eight. Add their outer products in reverse order and track the
product of the positive eigenvalues, initially one. At fixed rank this
product is multiplied by at least $1+\sigma^2/64$. Indeed, the matrix
determinant lemma on the current span uses the quadratic form equal
to the squared minimum representation norm. On a rank increase the
multiplier is the squared distance of the new column from the old
span, by expanding in an orthonormal basis enlarged by one direction.
The rank-increasing columns span the accumulated space at every step.
Their squared-distance factors multiply to their Gram determinant,
a positive integer. With $h$ bad columns and rank $r>0$, the trace is
$2h$, so
\[
              (1+\sigma^2/64)^{h-r}\le(2h/r)^r .
\]
For $s=h/r\ge 2^{40}$, $(s-1)2^{-33}>\log(2s)$ and
$\log(1+\sigma^2/64)>2^{-33}$, which is impossible. Rank zero is empty.

For every good column take $e_t$ minus its minimum-norm representation
on later columns, with zeros elsewhere. Assemble these vectors as
columns of $U$. Then $CU=0$ and the columns are mutually orthogonal,
since each column is orthogonal to all kernel vectors supported on its
strict future. Thus $\n U\le\sqrt{1+\sigma^2}$. Write $I$ for the
embedding of the good coordinates. The matrix $U-I$ has column norms
at most $\sigma$. Its good rows also have norm at most $\sigma$, as
each such row of $U$ already has an entry 1. Its bad rows have norm
at most two.

Subtract $C$ from the actual label matrix with columns
$\alpha_t e_{\ell(t)}-\beta_t e_{r(t)}$. Each residual column has at
most one nonzero entry. Divide the nonzero residual rows $w^{(e)}$
by their norms to form $T$. Then $\n T\le1$ by disjoint supports.
Use Lemma~\ref{lem:branch} on the good coordinates with the coordinate
rows, the good rows of $U-I$ divided by $\sigma$, its bad rows divided
by two, and the rows of $TU/2$. Each row has norm at most one. The
column sums of squares are bounded by $1+1+(1+\sigma^2)/4<3$.
For the resulting leaf vectors set $u=Uy$. On good depths
$u_t=c'_h+\xi_t$ with $|c'_h|\le3/2+A_0\sigma=7/4$, by strict
triangularity of $U-I$. At every depth $u_t$ uses only the history
through that depth, $|u_t|\le2A_0$, and on every leaf
$|w^{(e)}u|\le 2A_0\n{w^{(e)}}_2$. With no good columns use $u=0$.

Pair $q_t$ with $u_t$ on the nodes at depth $t$ and sum. Good depths
give at least $d_t-(7/4)D_t\ge d_t/15$. On bad depths the magnitude
is bounded by $2A_0(23/15)b$ since $\n{q_t}\le d_t+D_t$.
Passing to the projected labels costs at most $2A_0\sum E_t$.
Summing at the leaves, the $C$ part vanishes on each leaf
by $Cu=0$. With $S_b=\sum_{t\text{ at }b}d_t$, the residual is at most
\[
   2A_0 L\sum_e\n{w^{(e)}}_2
        \le 2A_0(23/15)\sqrt{p b S_b},
\]
by \eqref{eq:local} and the one-entry residual columns. Consequently
\[
 S_b/15\le 2^{12}\left(2^{40}p b+\sum E_t+\sqrt{p b S_b}\right).
\]
Use $2^{12}\sqrt{p b S_b}\le S_b/30+(30/4)2^{24}p b$.
Over the scales $\sum p b\le8\sum w_e$, by the two copies and the
geometric sum starting below $2w_e$. This gives the claimed constant.
\end{proof}

\section{Normalization and an increase in distance}\label{s:metric}
\subsection{Grouping the prices}
Let $m_{it}=\n{p_{it}}$, and let $M_i$ be the contribution of row $i$
to $M$. The nonnegative projection losses
$m_{it}-\n{\pi p_{it}}$ sum to at most $M_i$ on that row. For $t>1$
use $m_{it}-m_{i,t-1}+\n{p_{i,t-1}-\pi p_{it}}$ and at $t=1$ use
$m_{i1}$. The variation of $m_{it}$, including the last drop to zero,
is at most $2M_i$, since each downward change is paid by the
corresponding price change and the total rise is no larger.

At a profitable depth let $A_1=a_t m_{i_t,t}$ and $A_2=c_t m_{j_t,t}$,
and $U=\max(A_1,A_2)$. Let $e$ be the sum of the two projection
losses multiplied by the corresponding edge weights.
Then $|A_1-A_2|\le D_t+e$ and $\sum e\le M/2$. If
$U>4\min(A_1,A_2)$, then $d_t\le 5U/4$ and $e>U/12$. Discard these
depths at cost at most $15M/2$.

For the rest group by $2h\le U<4h$ with $h$ a power of two.
Set $L=8h$. In the entire tree of each row form prices
\[
 z_{it}=L\phi(m_{it}/h)\,p_{it}/m_{it},\qquad
                 \phi(s)=\min(1,(2s-1)_+),
\]
using zero at zero mass. At a retained depth each incident row has
original mass at least $h$. Its new price thus has norm $L$.
Take $x_t=z_{i_t,t},\ y_t=z_{j_t,t},\ \alpha_t=A_1/L,\ \beta_t=A_2/L$.
These give the original $q_t$ exactly, and \eqref{eq:local} holds
because $|A_1-A_2|\le\n{q_t}\le(23/15)d_t$.

The sum of the new variations, with final drops, over all groups is
at most $128M$. Indeed, for successive prices $a,b$ of masses $s,t$
and $v=\n{a-\pi b}$, taking a normalized zero price as zero,
\[
 \min(s,t)\n{a/s-\pi b/t}\le v+|s-t|.
\]
The sums over dyadic $h$ of $h\min(\phi(s/h),\phi(t/h))$ and
$h|\phi(s/h)-\phi(t/h)|$ are at most $4\min(s,t)$ and $2|s-t|$.
For the latter use the disjoint intervals $(h/2,h)$ on which the
scaled functions $h\phi(\cdot/h)$ have slope two. Factoring out
the smaller coefficient gives a total at most $8(4v+6|s-t|)$.
Sum on each row and use the preceding mass variation bound.

Within a group discard a depth if either endpoint loses more than
$2^{-18}L$ in projection, or if the weighted sum of their losses
with weights $\alpha_t,\beta_t$ exceeds $d_t/15$. The total cost of
all discards including the first kind above is at most
\begin{equation}
                  (15/2+128(2^{18}+15))M<2^{27}M              \label{eq:discard}
\end{equation}
when $M>0$. When $M=0$ the prices are all zero.
At a remaining depth omit the index $t$. Then
$L|\alpha-\beta|\le D_t+d_t/15\le 3d_t/5$. From
$q=\alpha(x-y)+(\alpha-\beta)y$ we obtain
\begin{equation}
        2b/5<\n{x-y}\le64d_t\le64b
        \qquad (b/2<d_t\le b,\ b=L2^{-k}).                 \label{eq:gap}
\end{equation}

\subsection{A metric on signed prices}
For prices of norm at most $L$, write $x\wedge y=x\otimes y-y\otimes x$
with the entrywise $\ell_1$ norm, and define
\[
 B(x,y)=\n{x-y}+\n{x\wedge y}/L,\qquad
                \rho(x,y)=\frac{L B(x,y)}{L+B(x,y)} .
\]
Projection does not increase either term of $B$, using projection
in both tensor factors. We have $B\le4L$, $B\le3\n{x-y}$ and hence
$\n{x-y}/5\le\rho(x,y)\le3\n{x-y}$. The identity
$x\wedge z=x\wedge y+y\wedge z+(x-y)\wedge(z-y)$ gives
$B(x,z)\le s+t+2st/L$ for $s=B(x,y),t=B(y,z)$.
For $f(s)=Ls/(L+s)$,
\[
             f(s+t+2st/L)=\frac{f(s)+f(t)}{1+f(s)f(t)/L^2}.
\]
This proves the triangle inequality.
\begin{lemma}\label{lem:gain}
At each remaining depth,
\begin{equation}
              \rho(x,y)-\rho(\pi x,\pi y)> b/26624.       \label{eq:gain}
\end{equation}
\end{lemma}
\begin{proof}
Normalize $u=q/d_t$ and $v=y/L$, and put $P=\pi u,\ Y=\pi v$.
For each parent $h$ write
\[
 \begin{aligned}
 m_h&=|Y_h|,& e_h&=\sum_{\pm}|v_{h\pm}|-m_h,\\
 p_h&=|P_h|,& G_h&=\sum_{\pm}|u_{h\pm}|-p_h .
 \end{aligned}
\]
These numbers are nonnegative. We have $\sum m_h\ge1-2^{-18}$,
$\sum e_h\le2^{-18}$ and $\sum p_h<8/15$. Since the absolute
sibling differences of $u$ sum to one, $\sum G_h>7/15$.

Project $u\wedge v=\alpha(x\wedge y)/(d_t L)$ first in the second
factor, then in the first. Counting only the latter loss gives
\begin{equation}
 \begin{aligned}
 V_{hk}&=\sum_\pm|u_{h\pm}Y_k-v_{h\pm}P_k|-|P_hY_k-Y_hP_k|\ge0,\\
 \alpha[B(x,y)-B(\pi x,\pi y)]&\ge d_t\sum_{h,k}V_{hk}.
 \end{aligned}                                                \label{eq:wedge}
\end{equation}
Write $W_{hk}=V_{hk}+e_h p_k$ and $\mathcal W=\sum_{h,k}W_{hk}$.
For $a=P_hY_k,\ c=Y_hP_k$, the triangle inequality on each child gives
\[
              G_hm_k+|a|\le W_{hk}+|a-c|+|c|.
\]
Thus $G_hm_k\le W_{hk}+2m_h p_k$. Moreover if $P_hY_h$ and $P_kY_k$
belong to the same sign class (put zeros in the positive class),
then $ac\ge0$. If $|a|\ge |c|$ this gives $G_hm_k\le W_{hk}$.
Otherwise $G_km_h\le W_{kh}$ by the reversed comparison.

Put $z_h=\min(G_h,4m_h)$ and $Z=\sum z_h$. Summing the first
bound in $k$ gives $G_h/2\le\sum_k W_{hk}+2m_h$, whence
$G_h\le2\sum_k W_{hk}+z_h$. For each same-class pair the second
bound gives $z_h z_k\le4(W_{hk}+W_{kh})$.
Writing $Z_+,Z_-$ for the two class sums, we get
\[
        7/15<2\mathcal W+Z,\qquad
        Z^2\le2(Z_+^2+Z_-^2)\le16\mathcal W.
\]
If $\mathcal W\le1/128$ then $Z>2/5$ and $Z^2\le1/8$, a contradiction.
Thus $\sum V_{hk}>1/128-2^{-18}>1/256$.
By \eqref{eq:wedge}, $\alpha\le1/2$ and $d_t>b/2$, the loss of $B$
exceeds $b/256$. Using $f'\ge1/25$ on $[0,4L]$ gives a loss of
$\rho$ greater than $b/6400$.
\end{proof}

\section{Rows, motion and marks}\label{s:marks}
Fix a nonempty group of retained depths. Use the rows appearing in it,
or any additional rows that have norm $L$ at some depth in this group
of normalized prices. Let $m$ denote their number, $B$ the largest
scale $b$ in this group, and
\[
 \delta_l(t)=\n{Z_l(t)-P_t Z_l(t+1)},\quad
 V=\sum_{l,t<n}\delta_l(t),\qquad W=V+mB .
\]
Here $Z_l(t)$ denotes the normalized row price at a full depth $t$.
Use the original normalized prices at all times, even if no
endpoint of the group is observed at that depth. The cost $mB$ is bounded
by the sum of normalized variations with terminal drops, as each row
attains norm $L\ge B$. In particular
\begin{equation}
                            \sum_{\rm groups}W\le256M .       \label{eq:W}
\end{equation}

Motion is on one ordered time axis for all rows. In a step $t$ to
$t+1$, interpolate each row linearly to $P_t Z_l(t+1)$, then pass to
depth $t+1$ with all older projections unchanged. Distinguish the two
sides of each depth change. At any position $u$, $P_u$ means projection
to its current depth. Between positions $u\le v$ the directed distance
$\n{Z_l(u)-P_u Z_l(v)}$ is bounded by actual motion and satisfies the
ordered triangle inequality. We also use assigned lengths $\ell_l(t)$
dominating the actual motion, expended proportionally along each step.
Write $\ell_l[u,v]$ for their sum with proportional end pieces.
A row with zero movement can have positive assigned length.

For estimates involving lengths, adjoin a final segment shortening
each terminal price toward zero by $\min(B,\n{Z_l(n)})$. Give each
row length $3B$ on this segment. End norms are at most $L-B$.
This segment is excluded from the discrete radius calculations.
Write $\cost$ for the total assigned length including these tails.
A price at any position may be extended to a terminal price preserving
its norm by sending each entry down one fixed child at each step.
Any earlier projection of this extension is its original projection.

Fix the constants
\begin{equation}
 \theta=2^{-72},\quad r=\theta/64,\quad \eta=2^{-84},\quad
 \eps=2^{-112},\qquad w=\eta/16.                          \label{eq:parameters}
\end{equation}
In particular $13\eps<\min(r/16,\eta/1000)$.
For each scale $b$, scan the endpoints at that scale in reverse time
order, breaking a tie at a depth in either order. Reuse an existing
mark of this scale if its price projects to within $\theta b$ of the
current endpoint. Otherwise make the current endpoint a new mark.
For a mark $A$ write $t_A,b_A,x_A,y_A$ for its depth, scale, marked
endpoint and opposite endpoint. At the same scale any two marks
satisfy
\begin{equation}
       \n{x_A-P_{t_A}x_C}>\theta b_A\qquad(t_A\le t_C).    \label{eq:sep}
\end{equation}
Every depth has only one scale, with at most two marks.
Use the terminal extensions of marks in Lemma~\ref{lem:terminal}.
Then $E_t\le\theta b\le2\theta d_t$, and each label is used at its own
scale only. Absorbing the errors gives
\begin{equation}
              \sum_{\rm group} d_t\le 2^{63} Z,\qquad
                             Z:=\sum_A b_A.              \label{eq:marks}
\end{equation}
We will pay this one family of marks without changing the original
prices, motions or depths.

\paragraph{Round parameters.}
All subsequent estimates use an integer $T\ge2$ and
\begin{equation}
 \begin{gathered}
 U=\lfloor T/2\rfloor,\quad g=2+\lceil\log_2 T\rceil,\quad
 D=2^{30}T^4,\quad H=D^2,\quad K=D^4,\\
 J=512g,\qquad Q=2^J .
 \end{gathered}                                             \label{eq:round}
\end{equation}
In particular $T\le3U$, $\log_2 D\le12g$, and $30H<K$.
The letter $D$ without a time subscript is a parameter distinct
from $D_t$ in \eqref{eq:prices}. The common choice of $J$ is only for
convenience. Scales with the same dyadic exponent modulo $J$ differ
by at least a factor $Q$ when distinct.

\section{Paying for separated endpoints using labels}\label{s:transfer}
A row may stay close to a mark after projection to its birth depth
yet move considerably at finer depths. We first bound the cost of
intervals that hide a large displacement of this kind.

\begin{lemma}\label{lem:excursion}
On each row consider a finite family of intervals $I=[s_I,t_I]$
with dyadic scales $b_I$ from our list. On one row at one scale their
interiors are disjoint. Put
\[
 d_l(u,v)=\n{Z_l(u)-P_u Z_l(v)},\quad
 D_I^0=d_l(s_I,t_I),\qquad
 D_I=\sup_{s_I\le u\le v\le t_I}d_l(u,v).
\]
For any $a>0$,
\[
               \sum_{I:\ D_I-D_I^0>a b_I} b_I\le16\cost/a .
\]
\end{lemma}
\begin{proof}
Work on one row with the indicated intervals, keeping a partition of
the full row initially consisting of its endpoints. Its length, the
sum of successive directed distances, is nondecreasing under refinement
and at most the row length. Choose a remaining interval of largest
scale and insert $s_I,u,v,t_I$ where $d_l(u,v)>D_I^0+a b_I$.
Remove all intervals containing any inserted point in their interior.
This removes the chosen interval as well. No old partition point was
in its interior. If the old enclosing subinterval was $[c,d]$, its
contribution was at most $d_l(c,s_I)+D_I^0+d_l(t_I,d)$, whereas the
new sum includes the two outside distances and $d_l(u,v)$. Thus the
increase exceeds $a b_I$. At most four intervals per scale are removed,
of total weight at most $8b_I$ by geometric summation. Summing the
increases proves even the factor eight. If the overlap multiplicity of
the interiors is at most $c_0$, greedy interval coloring on each scale
gives the stated inequality with the right side multiplied by $c_0$.
\end{proof}

For the next lemma, a \emph{witness} for an endpoint at $t_A$ is a
row and a position on it at or after $t_A$. A \emph{label} $e$ consists
of a scale $b_e$, a terminal price $\mathcal Z_e$, and a physical
supporting row. Its support interval is the closed interval of times
from the first to the last mark using it. Distinct labels may have
identical data. Each use of the lemma has its own input family.

\begin{lemma}\label{lem:transfer}
Take any subfamily of marks, with $Z$ now its weight, and parameters
\eqref{eq:round}. Assume the following.
\begin{enumerate}
\item For each $A$ there are $U$ witnesses on distinct rows $l$,
with positions $u$ satisfying $\ell_l[t_A,u]\le Hb_A$ and
$\n{x_A-P_{t_A}Z_l(u)}<r b_A/8$.
\item At $t_A$ there are at most $T$ physical rows at distance at most
$10H b_A$ in price norm from $x_A$.
\item Each $A$ uses a label $e=e(A)$ with $b_e=b_A$ and
$\n{x_A-P_{t_A}\mathcal Z_e}\le66b_e$. On the whole support interval,
its supporting row $l$ satisfies
$\n{Z_l(v)-P_v\mathcal Z_e}\le H b_e$. For a row and scale at most
$F\le2^{94}H$ supports overlap at a point. Both witnesses
and supports use rows from the population tested in the second
hypothesis.
\end{enumerate}
Then with $Y=\sum_e b_e$ over used labels,
\begin{equation}
                     Z\le2^{92}\left(g\cost/U+Y\right).       \label{eq:transfer}
\end{equation}
\end{lemma}
\begin{proof}
\emph{Intervals and cuts.}
For each witness use the segment from its witness position up to
the first time the projected distance from $x_A$ reaches $r b_A$.
The tail ensures existence. Call this the post-visit segment, and
the interval from $t_A$ to the same end the full segment. On a row
at a scale the post-visit segments are disjoint by \eqref{eq:sep}.
The full segments have multiplicity at most
$c_0=4+\lceil4H/\theta\rceil$. Indeed, at a common point all but at
most one of their visits are still ahead within length $Hb_A$.
Any two of these visits are separated by motion at least
$(\theta-r/4)b_A$ upon projection to the earlier birth depth.

The directed distance between the ends of a full segment is at most
$(H+2r)b_A$, using its witness. Put $H'=100c_0$. Delete the witness
if any subinterval of the full segment has directed distance above
$H'b_A$. By Lemma~\ref{lem:excursion} the sum of $b_A$ over deleted
witnesses is at most $16c_0\cost/(H'-H-2r)\le\cost$.
At the birth time $t_C$ of each mark $C$ inspect the rows in its
$10H b_C$ ball. On those rows, for scales $b\le b_C/Q$,
delete any full witness segment containing $t_C$ and cut any label
support containing $t_C$ at that time. Split the users on the two
sides, retaining the \emph{same} terminal price for both pieces.
Shrink each support to the span of its remaining users, dropping
empty pieces. No small-scale user can occur exactly at the cut, as
the birth depth has scale $b_C$. This ensures the new supports all
avoid the cut. All tests use the original list of marks in this invocation,
before any deletion. Nonempty copies keep the original supporting
row and receive separate indices.

The extra deleted witness weight is at most $2Tc_0 Z/Q$ and the
extra label weight is at most $2TF Z/Q$. These bounds follow by
summing the geometric series on each inspected row. Drop a mark
losing more than half its witnesses. Their total weight is at most
$2(\cost+2Tc_0 Z/Q)/U$. Keep the surviving marks, their surviving
segments and the split labels. Restrict supports to the remaining
users. The parameters give
\begin{equation}
          Q>10^7(1+T)(1+F)(1+H'+c_0)/r,                    \label{eq:Q}
\end{equation}
since $c_0\le2^{75}H$, $1+H'+c_0\le2^{84}H$ and
$\log_2 H\le24g$.

\emph{Choosing one recipient per label.}
Work within one residue class modulo $J$ of the scale exponent.
Use only surviving marks and the segments and labels retained for
them. Write $u_e$ for the last use of a split label and
$f_A(e)=\n{x_A-P_{t_A}\mathcal Z_e}$. A mark $A$ is a candidate for
$e$ if
\[
       b_A\ge Q b_e,\qquad t_A\le u_e,\qquad f_A(e)\le2r b_A,
\]
with the following additional requirement. At every birth time
$v\in[t_A,u_e]$ there must be a surviving full segment or label
support containing $v$, of scale at most $b_A$, whose row $l$ satisfies
\begin{equation}
          \n{Z_l(v)-P_v\mathcal Z_e}\le3H' b_A+500b_e .      \label{eq:bridge}
\end{equation}
The row may depend on $v$. At most one candidate exists at a given
scale, by \eqref{eq:sep}. If candidates $A,C$ have $b_A<b_C$,
then $t_C<t_A$. Otherwise at $v=t_C$ the segment or support in
\eqref{eq:bridge} for $A$ is at scale at most $b_C/Q$, on a row at
distance at most $2r b_C+3H'b_A+500b_e<10H b_C$ from $x_C$.
It should have been deleted or cut. Give each label having candidates
to the unique candidate of \emph{smallest} scale.

\emph{Charging heights.}
On each surviving post-visit segment of $A$ place the heights
$r b_A/4<y<r b_A$ at their first attainment by the projected distance
from $x_A$. Divide the Lebesgue measure of these heights equally
among the surviving witnesses of the mark. The density on a segment
is at most $2/U$ relative to its assigned length, since the distance
is 1-Lipschitz along that length. More explicitly, the heights placed
in any subinterval lie in the range of that distance on the subinterval.
It is continuous in assigned length, including at a depth change
after projecting to $t_A$. On each step it is piecewise linear, so
one can also split into finitely many linear pieces to obtain this
density bound. The total amount per mark is $3r b_A/4$.

At a common row position among the post-visit segments in this residue
class, larger scales were born earlier. Indeed, an earlier smaller
full segment would have survived across the larger birth on the same
row. At the latter birth that row was in the inspected ball by the
larger mark's witness and its delay. This contradicts deletion.
Pay the smallest scale present directly from row length. There is
at most one such segment there, so direct charges total at most
$2J\cost/U$ over the classes.

For any other height of $A$ at the position, let $B'$ be a smaller
mark present there, with $t_{B'}>t_A$. Initially set $e=e(B')$.
Projecting the common point gives
\[
                   |y-f_A(e)|\le(66+r)b_e\le200 b_e .
\]
In particular $f_A(e)\le2r b_A$. For \eqref{eq:bridge} until $t_{B'}$
use the full segment of $A$. From each such $v$ to the common point
its directed distance is at most $H'b_A$, and the common point
projects at $t_{B'}$ to within $(66+r)b_e$ of the label. From
$t_{B'}$ through $u_e$ use the supporting row of $e$. Thus $A$ is a
candidate.

Among labels $e$ in this class for which $A$ is a candidate and
$|y-f_A(e)|\le200b_e$, take one of largest scale. If its recipient is
$C\ne A$, then $t_A<t_C\le u_e$ and
$Q b_e\le b_C\le b_A/Q$. Switch to $e'=e(C)$. At $t_C$ and all
earlier depths the two terminal projections differ by at most
$(66+2r)b_C$. More precisely,
$|y-f_A(e')|\le 200b_e+(66+2r)b_C\le 200 b_{e'}$.
Using $y<r b_A$ and $200b_{e'}\le r b_A$ gives $f_A(e')\le2r b_A$. Up to $t_C$ the existing rows in
\eqref{eq:bridge} still work because
$500 b_e+(66+2r)b_C\le500 b_{e'}$. Thereafter use the new supporting
row up to its last use. Thus $A$ remains a candidate.
Since $b_{e'}=b_C>b_e$, this contradicts maximality. The chosen
label is therefore received by $A$.

For a fixed $A$, on every row all its nondirect heights are in the
\emph{same} union of intervals of radii $200 b_e$ around $f_A(e)$
for labels received by $A$. Averaging over its rows costs at most
the length of this union. Since each label has only one recipient,
\[
 \frac{3r}4 Z\le
 \frac{3r}{2U}(\cost+2Tc_0 Z/Q)+\frac{2J}U\cost+400(Y+2TFZ/Q).
\]
By \eqref{eq:Q} the coefficient of $Z$ on the right is at most $r/4$.
Substituting $J=512g$ and $r=2^{-78}$ proves \eqref{eq:transfer}.
\end{proof}

\section{Rows visiting both endpoints}\label{s:double}
A double visit of a row $l$ at a mark $A$ consists of two positions
at or after $t_A$, within assigned length $H b_A$ from $t_A$ on that
row. Upon projection to $t_A$ the positions lie within $\eta b_A$
of $x_A$ and $y_A$, respectively, in either time order.
\begin{lemma}\label{lem:double}
Counting a pair $(A,l)$ only once,
\[
             \sum_{(A,l)\text{ with a double visit}} b_A
                         \le2^{116}g\cost .
\]
\end{lemma}
\begin{proof}
Choose one pair of positions for each such visit and parameterize each
row by its assigned length. For the argument temporarily separate all
zero-length steps and depth changes by arbitrarily small lengths.
At a depth change one may hold the older state and then pass to the
new state. Extend outside the row by holding the endpoint prices
projected to depth zero, at depth zero. Select a point of depth less
than $t_A$ just before the change into $t_A$, using the left extension
at the first depth. As the table is finite and the smallest scale is
positive, this earlier point and the two visits span at most $4H b_A$
after the perturbation. The chosen positions are retained. On every
interval the endpoint distance in price norm after projection to its
minimum depth is bounded by the length inside the perturbed row.

For each scale $b$ use a coarse grid of step $16Hb$ with a common
random translation, uniform over one largest period on the row.
Use its $J$-fold bisection as the fine grid. Its step is at most
$\eta b$. The three selected points fall together in a coarse cell
with probability at least $3/4$. For any cell $I$ let $l(I)$ be the
$\rho$ distance between its endpoints projected to its minimum depth.
The sum of these lengths is nondecreasing under refinement, by
projection and the triangle inequality, and is at most three times
the row length.

Fix a coarse cell of minimum depth $s$. On its fine grid points
let $F$ be the $\rho$ distance to the coarse left endpoint after
projection to depth $s$. For each fine cell put $e(I)=l(I)-\Delta F$.
These numbers are nonnegative and sum to the length increase under
refinement. For a captured pair round both visit positions inward
to fine grid points. The gap \eqref{eq:gap} ensures that the rounded
points remain distinct. Each projects to within $2\eta b$ of the
intended endpoint. All cells between them have minimum depth at least
$t_A$, whereas $s<t_A$. With $l_A,e_A$ the sums over these cells,
\[
 l_A\ge\rho(x_A,y_A)-12\eta b,\qquad
 \Delta F_{\rm pair}\le\rho(\pi x_A,\pi y_A)+12\eta b\le193b .
\]
By \eqref{eq:gap} and \eqref{eq:gain}, $l_A>b/40$,
$e_A\ge b/30000$ and $e_A\ge l_A-193b$. Hence
$l_A+b\le 2^{23}e_A$.

Use cumulative $l$ as a coordinate on the fine grid. Each pair gives
an interval, marking the endpoint that represents $x_A$. If two
intervals overlap in their interiors, their original time intervals
overlap. Their union is then entirely at or after the earlier birth,
so by \eqref{eq:sep} the marked endpoint coordinates are separated by
at least $\theta b/13-12\eta b>\theta b/20$. Here we used the weaker
bound $\rho\ge\n{x-y}/13$ to allow slack. Select interior-disjoint
intervals greedily in decreasing length, assigning each rejected one
to a selected interval it overlaps. A selected interval of length $a$
and all its assigned intervals lie in a span of length $3a$. In any
subinterval of length $\theta b/40$ at most one left marked endpoint
and one right marked endpoint occur, as all interval lengths exceed
$b/40$. Thus at most $2+240a/(\theta b)$ pairs are paid by that
selected interval. A fine cell with $l(I)=0$ has $e(I)=0$, so any cell
with positive excess has positive length in the cumulative fine
length coordinate. Two selected intervals containing that cell
would overlap in their interiors. Total captured
weight in this coarse cell is at most $2^{31}/\theta$ times its
refinement increase.

In each residue class of exponents modulo $J$ the fine grid at one
scale is the next coarse grid, inserting empty scales if needed.
Use the same shift on this row throughout the class.
Telescope, take expectations, and sum on the rows. The bound is
$4J(2^{31}/\theta)$ times the perturbed total length. Sending the
perturbations to zero gives the claimed bound.
\end{proof}

\section{Successive radii on the same rows}\label{s:ranks}
Start at $T_1=m+1$. At round $i$ apply \eqref{eq:round} with $T=T_i$,
using subscripts $i$ for all its parameters. Set $T_{i+1}=U_i$
and stop after the round with $U_i=1$. For $k\ge1$ define
\[
        \eps_k=\eps\left(1-\frac{1}{2+\lceil\log_2 k\rceil}\right).
\]
Thus $\eps_{T_i}-\eps_{U_i}\ge\eps/g_i^2$. We will use
\begin{equation}
       \sum_i g_i^3/U_i\le
          3\sum_{q\ge1}(q+2)^3/2^{q-1}=564.                \label{eq:sum}
\end{equation}
Indeed, at most one $T_i$ lies in $(2^{q-1},2^q]$, and $T_i\le3U_i$.
For the identity one can telescope
$F(q)-F(q+1)/2=(q+2)^3$ with
$F(q)=2q^3+18q^2+66q+102$.

\subsection{The invariant and the new lengths}
Use $R^0_l(t)=4B$ and $\ell^0_l(t)=3\delta_l(t)$. At the start of a
round, write $R=R^{i-1},\ \ell=\ell^{i-1},\ T=T_i$. At full times
we require $0\le R\le4B,\ \ell_l(t)\ge3\delta_l(t)$ and
\begin{align}
 |R_l(t)-R_h(t)|&\le\rho(Z_l(t),Z_h(t)),\nonumber\\
 R_l(t)-R_l(t+1)&\le\ell_l(t), \nonumber\\
 \#\{h:\rho(Z_l(t),Z_h(t))<R_l(t)\}&<T .                    \label{eq:inv}
\end{align}
The last line counts the row itself when its radius is positive.
These statements hold initially.

For the step $t$ to $s=t+1$ define the list at the \emph{end} of the
step by
\[
             \N_l(s)=\{h:\rho(Z_l(s),Z_h(s))<R_l(s)/8\}.
\]
Any fixed $h$ appears in fewer than $T$ lists. Take a list containing
it with maximal radius. The centers of all these lists lie within
one quarter of that maximal radius of its center, so apply
\eqref{eq:inv}. For each step solve simultaneously for
$\ell'=\ell^i$ by
\begin{equation}
 \ell'_l(t)=(1+2/K)\ell_l(t)+
       \frac{(R_l(s)-R_l(t))_+}{D}
          +\frac1D\sum_{h\in\N_l(s)}\ell'_h(t).           \label{eq:share}
\end{equation}
The matrix of the final term has column sums at most $T/D<1$.
The convergent geometric series gives a unique nonnegative solution,
dominating $\ell$ and satisfying
$\ell'_h(t)\le D\ell'_l(t)$ for $h\in\N_l(s)$.

Put $\mathcal W=mB+\sum_{l,t<n}\ell_l(t)$ and define $\mathcal W'$
likewise. By \eqref{eq:inv} the positive changes of each radius sum
to at most $4B$ plus the row length. Thus
\[
 \mathcal W'\le
  \frac{1+2/K+4/D}{1-T/D}\mathcal W\le(1+20T/D)\mathcal W .
\]
Initially $\mathcal W\le3W$. Since
$20\sum_i T_i/D_i\le20\cdot2^{-30}\cdot8/7<1/2$, each
$\mathcal W'$ is at most $6W$. The total length with tails at each
round is at most $8W$. Each radius has total variation over all rows
and steps at most $16W$ by the drop bound and its terminal upper bound.

\subsection{Scores with persistent tests}
In round $i$, for a row $l$ at time $t$ and a candidate row $h$ at a
full time $u\ge t$, write
\[
            a_k=R^{k-1}_l(t),\qquad c_k=R^{k-1}_h(u).
\]
Define the score to be the maximum of the distance
$\rho(Z_l(t),P_t Z_h(u))$ and \emph{all} the following terms for
$1\le k\le i$:
\begin{equation}
        (a_k-c_k)_+,\qquad (c_k-a_k)_+/D_k,\qquad
          \min\{\ell_h^k[t,u]/D_k,\ a_k/K_k\}.             \label{eq:score}
\end{equation}
First minimize over $u$ separately for each physical row $h$. Take the
$U_i$-th smallest of the resulting row values, capped at $4B$, and
denote it by $\widetilde R^i_l(t)$. Set
\begin{equation}
                 R_l^i(t)=\min(R_l^{i-1}(t),\widetilde R_l^i(t)).
                                                               \label{eq:min}
\end{equation}
The cap on waiting in \eqref{eq:score} permits distant rows to change
at unrelated rates. The upper and lower radius comparisons have
different coefficients.

\begin{lemma}\label{lem:invariant}
Conditions \eqref{eq:inv} hold at the next round with $R^i,\ell^i$
and $U_i$ in place of $R,\ell$ and $T$, including $U_i=1$.
\end{lemma}
\begin{proof}
For $u=t$ the score is exactly the distance, by the earlier horizontal
bounds. This proves the population bound. Every term is 1-Lipschitz
in the current center in $\rho$, using those same bounds. Minima,
maxima and order statistics preserve this property.

For the drop bound, fix a candidate $(h,u)$ with $u\ge s=t+1$.
Consider first just the distance and the three terms for a fixed
$k\le i$. Temporarily write $R=R^{k-1}$, $\ell=\ell^{k-1}$,
$\ell'=\ell^k$, $D=D_k$ and $K=K_k$. Put $a=R_l(t)$, $a'=R_l(s)$.
Going from $s$ back to $t$, the increases of the distance and the
two radius comparisons are at most $3\delta_l(t),\ell_l(t)$ and
$(a'-a)_+/D$, respectively. They are all at most $\ell'_l(t)$ by
\eqref{eq:share}.

Let $z$ be the maximum at $s$ of the distance and the three terms
for this $k$, and let $v=\ell'_l(t)$. If $a\le K(z+v)$, the waiting
term at $t$ is at most $z+v$ by the cap. Otherwise
$a'\ge a-v>Kz$. Now the waiting term at $s$ forces
$\ell'_h[s,u]\le Dz$. As lengths dominate three times actual motion,
\[
 \rho(Z_l(s),Z_h(s))\le
 \rho(Z_l(s),P_s Z_h(u))+\ell'_h[s,u]\le(1+D)z<a'/8.
\]
Hence $h\in\N_l(s)$, so $\ell'_h(t)\le Dv$. The waiting term at
$t$ is at most $(Dz+Dv)/D=z+v$ in this case as well.

This proves the fixed-candidate comparison for each $k$, using only
the invariant before round $k$ and its own length equation.
As $\ell^k\le\ell^i$ stepwise, the full maximum has drop at most
$\ell_l^i(t)$. Candidates at $s$ are available at $t$. Taking the row
minima and the rank, then applying the cap and \eqref{eq:min}, preserves
the drop bound.
\end{proof}

\subsection{The two first rounds of a mark}
At an endpoint on row $l$ of a mark $A$ let its first round be the
least $i$ with $R^i_l(t_A)<\eps_{U_i}b_A$. It exists since at rank one
the row itself gives zero. At this first crossing,
\begin{equation}
  R^{i-1}_l(t_A)\ge\eps_{T_i} b_A,\quad
  R^i_l(t_A)=\widetilde R^i_l(t_A)<\eps_{U_i}b_A .          \label{eq:cross}
\end{equation}
Thus it has $U_i$ distinct witnesses passing the full score test at
this threshold. Nothing is inferred about new witnesses from an
inherited small radius alone.

For each mark denote the first rounds for $x_A,y_A$ by $i,j$,
respectively. In formulas at its birth we use $x,y$ as row subscripts
and write $b=b_A$. Suppose first that
\begin{equation}
                         R^{i-1}_x\le(K_i+192)b .           \label{eq:medium}
\end{equation}
This includes $j<i$, since \eqref{eq:min} gives $R_y^{i-1}\le\eps b$
then, and \eqref{eq:gap} gives $\rho(x_A,y_A)\le192b$.
For any of the chosen witnesses $(h,u)$ for $x$, the two radius
comparisons in \eqref{eq:score} and \eqref{eq:cross} give
\[
         \eps b/g_i^2\le R_h^{i-1}(u)
                          \le(K_i+192+D_i\eps)b .
\]
Give each step length $\ell^i+|\Delta R^{i-1}|$, interpolating
the radius linearly with the step and keeping it constant on the
tail. The total including tails is at most $32W$. Starting at $u$
use length $\eps b/(4g_i^2)$. The segment projects within $r b/4$
of $x_A$, by $\n{\cdot}/5\le\rho$ and \eqref{eq:parameters}.
On one row and scale such segments have disjoint interiors, by
\eqref{eq:sep}. At a point in a segment the interpolated radius lies
in $[\eps b/(2g_i^2),4K_i b]$. This allows at most $128g_i$ scales,
since $\log_2 K_i\le48g_i$ and
$116+48g_i+2\log_2 g_i\le128g_i$. Integrating, the weight of all
marks satisfying \eqref{eq:medium} for fixed $i$ is at most
\begin{equation}
             32W\cdot128g_i\frac{4g_i^2}{\eps U_i}
                             =2^{126}g_i^3 W/U_i .         \label{eq:mediumcost}
\end{equation}
No limit on the delay to $u$ was needed in this case.

For every mark left to pay we now have
\begin{equation}
   j\ge i,\quad R_x^{i-1}>(K_i+192)b,\quad R_y^{i-1}>K_i b,
                         \quad R_y^i\le(192+\eps)b .        \label{eq:remaining}
\end{equation}
In its first round $i$ the marked endpoint has $U_i$ witnesses of
delay less than $D_i\eps b$ in length $\ell^i$ by \eqref{eq:score},
since $R_x^{i-1}/K_i>b$. The error projected to birth is less than
$13\eps b$. At birth there are fewer than $T_i$ physical rows in
the $10H_i b$ ball of $x_A$, using $30H_i<K_i$ and \eqref{eq:inv}.
These verify the first two hypotheses of Lemma~\ref{lem:transfer}.

\section{Endpoints crossing in the same round}\label{s:same}
Consider the remaining marks with $j=i$ for a fixed $i$. Drop the
round subscripts on the parameters, write $\ell=\ell^i$, and let
$R=R^{i-1}$. Both ends now have the short-delay witnesses described
after \eqref{eq:remaining}.
\begin{proposition}\label{prop:same}
The total weight of these marks is at most $2^{205}g W/U$.
\end{proposition}
\begin{proof}
For marks with at least $U/2$ double-visiting rows,
Lemma~\ref{lem:double} pays at most $2^{120}gW/U$, since
$\cost\le8W$. At every other mark keep $h=\lceil U/2\rceil$
non-double-visiting witnesses on each side. The two lists are
disjoint, since each visit has length from birth at most $D\eps b$.
We still keep the original $U$ witnesses at $x_A$ for
Lemma~\ref{lem:transfer}.

\paragraph{Stopping rule.}
On both sides each chosen row waits until its own witness position
and then travels length $w b$ on that row. Stop as soon as at least
$h/2$ rows on one side have completed their segments. Choose that
side, breaking a tie arbitrarily. All rows could finish by the end of
their tails, so the rule terminates. On the winning side use only the
\emph{second half} of each completed segment. This gives at least
$U/4$ distinct rows. If $u$ is an interior position of such a half
on row $l$, away from the finitely many end events, and $X$ is the
winning endpoint, then
\begin{equation}
   wb/2\le\ell_l[t_A,u]\le Db,\qquad
                 \n{P_{t_A}Z_l(u)-X}<\eta b/8 .                \label{eq:active}
\end{equation}
At the same time the other side has a set $E_A(u)$ of at least
$U/4$ unfinished rows. For each $h'\in E_A(u)$ we have
\begin{equation}
 \begin{gathered}
 \ell_{h'}[t_A,u]\le Db,\qquad
        \n{P_{t_A}Z_{h'}(u)-X}>\eta b,\\
        \n{P_{t_A}(Z_{h'}(u)-Z_l(u))}\le(D+66)b .
 \end{gathered}                                                \label{eq:other}
\end{equation}
A row not yet at its witness has motion from $u$ to its witness at
most $D\eps b$. A row already there has traveled at most $w b$ more.
These facts and \eqref{eq:gap} give the length and upper distance
bounds. Were this row also within $\eta b$ of $X$ in projection at $u$,
it and its designated visit to the other endpoint would give a double
visit. The order of the two positions is immaterial.

\paragraph{Overlap of the selected halves.}
Fix a row $l$, a common time $u$ and an exponent class modulo $J$.
For each scale covering $u$ on $l$ take one selected half.
If $b_A>b_C$ for two representatives, then $t_A<t_C$. Otherwise
$w b_A/2\le\ell_l[t_A,u]\le D b_C$, impossible as
$Q>100(D+66)/w$. This is why a full completed segment was shortened.

Take $h'\in E_C(u)$. Its projected distance from $l$ at depth $t_C$
is at most $(D+66)b_C$ at $u$, so the distance after projection to
$t_A$ is less than $w b_A$. By \eqref{eq:active} and
\eqref{eq:other} for $A$ this excludes $h'$ from $E_A(u)$.
All the unfinished sets in the class are therefore pairwise disjoint.

We must also bound their combined size. Fix the largest representative
$A$. At $t_A$ the row $l$ is within $(D+1)b_A$ of $X$ by
\eqref{eq:active}. The horizontal and drop bounds in \eqref{eq:inv}
imply that its old radius at every full time through $u$ is greater
than $K b_A/2$. For any smaller representative $C$ and any
$h'\in E_C(u)$, the actual $\rho$ distance of $l,h'$ at the full time
$t_C$ is at most $3(3D+66)b_C$. This follows from their projected
distance at $u$ and both lengths from $t_C$ to $u$.

Trace the two rows backward from $t_C$ to $t_A$. At each step whose
end distance is below $K b_A/16$, the row $h'$ is in the list of
$l$ at the end. Hence $\ell_{h'}(t)\le D\ell_l(t)$ for that step by
\eqref{eq:share}. Going back one step increases the distance by at
most the two step lengths together, by projection contraction. By
induction the distance throughout is at most
\[
          3(3D+66)b_C+(1+D)D b_A<K b_A/16 .
\]
This puts every such $h'$ in the \emph{same} strict old-radius ball at
$l,t_A$. Only the sets after the largest representative are needed.
By \eqref{eq:inv} there are fewer than $T$ rows in that ball. Thus
the number of scales in this class is at most $1+4T/U\le13$.
Summing over the classes gives at most $13J$ scales at a row position.
Many segments of one scale may overlap there.

\paragraph{Constructing labels.}
On each row and scale use a grid of mesh $w b/8$ in length $\ell$.
Inside each selected half choose one full grid cell, and extend the
price at its right endpoint to a terminal price. On a zero-length
plateau choose the latest position, preserving projections at earlier
times. One can choose a cell strictly inside the half in length.
Merge equal row, scale and cell triples. The sum of scales of the
resulting prospective labels is at most
\[
                 (8/w)\,13J\cost\le2^{107}gW
\]
by integration of the number of scales, counting a cell once.
Retain each label independently with probability $1/U$. Each mark
has at least $U/4$ labels on distinct rows and hence is hit with
probability at least $1-e^{-1/4}\ge1/5$. A hit mark uses any one of
its retained labels.

The label error at the marked endpoint is at most $65b$ by
\eqref{eq:gap} and \eqref{eq:active}, even when the opposite side won.
From each use time to its grid position the length is at most $Db$.
The supporting row therefore stays within $Hb$ of the projected
terminal price throughout the span of the uses. At any one time the
grid positions of labels on this row and scale covering that time lie
within the next $Db$ in length. Their number is at most
$3+\lceil8D/w\rceil\le2^{94}H$. Applying Lemma~\ref{lem:transfer}
to the hit marks and taking expectations pays the nonexceptional marks
at cost at most $5\cdot 2^{92}(8+2^{107})gW/U$. Including the double
visits proves the proposition.
\end{proof}

\section{Endpoints crossing in different rounds}\label{s:different}
By \eqref{eq:remaining} only $i<j$ remains. Fix $j$ and consider all
earlier $i$. For a witness $(h,u)$ passing the score test at $y$ in
round $j$, \eqref{eq:score}, \eqref{eq:cross} and
\eqref{eq:remaining} give
\begin{align}
 \n{y_A-P_{t_A}Z_h(u)}&<13\eps b,&
                  \ell^i_h[t_A,u]&\le D_i\eps b,\nonumber\\
 R_h^{i-1}(u)&>(K_i-\eps)b, &&\nonumber\\
 R_h^{k-1}(u)&\le(192+\eps+D_k\eps)b &&(i<k\le j),\nonumber\\
 R_h^{j-1}(u)&\ge \eps b/g_j^2.                           \label{eq:signature}
\end{align}
The waiting bound uses $R_y^{i-1}/K_i>b$ at birth. The upper bounds
use $R_y^{k-1}\le R_y^i$ from \eqref{eq:min}. The lower bound for
the last row of \eqref{eq:signature} uses the threshold gap at round
$j$. In particular the intermediate upper bounds concern the witness
\emph{on its own row at its own time}.

\paragraph{One grid for all earlier rounds.}
For this fixed $j$ give each row adjusted step lengths
\begin{equation}
 \widehat\ell^{\,j}
  =\ell^j+|\Delta R^{j-1}|
          +\sum_{k=1}^j D_k^{-1}|\Delta R^{k-1}| .         \label{eq:gridlength}
\end{equation}
Interpolate radii linearly on steps and constantly on the usual
length-$3B$ tail. This total length is at most $32W$ by the variation
bounds in Section~\ref{s:ranks} and $\sum_k1/D_k<1/2$.

Let $a=\eps/(8g_j^2)$. For every row and scale make a grid of mesh
$ab$ in $\widehat\ell^{\,j}$. From each witness go forward at least
$ab$ and take the first subsequent grid point, at distance at most
$2ab$. The tail supplies enough length. Keep the full preceding
grid cell, choosing the last position on a plateau. Provisional
labels are indexed by $(i,j,h,b,\text{grid point})$.
On the whole cell,
\begin{align}
 R_h^{i-1}&>K_i b/2,&
 R_h^{k-1}&<K_k b/4 \quad (i<k\le j),\nonumber\\
 \eps b/(2g_j^2)&\le R_h^{j-1}\le (193+2D_j)b .             \label{eq:signaturecell}
\end{align}
Indeed, the variation of the $k$-th tested radius is at most
$2aD_k b$, and that of the last radius is at most $2ab$ by the
unweighted term in \eqref{eq:gridlength}. The estimates use
$D_k+200<K_k/4$.

The same $j,h,b$ and grid point can have \emph{only one} early index
$i$. If there were $i<i'$, the upper bound with $k=i'$ would
contradict the lower bound at $i'$. Moreover, at a row position the
last line of \eqref{eq:signaturecell} allows at most $128g_j$ scales,
as in \eqref{eq:mediumcost}. Integration over cells of length $ab$
therefore gives
\begin{equation}
 \sum_{i<j}\sum_{e\text{ provisional for }(i,j)} b_e
          \le 32W\cdot128g_j/a=2^{127}g_j^3 W .            \label{eq:alllabels}
\end{equation}
This step pays once across all earlier rounds.

\paragraph{A second grid for the waiting condition.}
The preceding grid uses $\widehat\ell^{\,j}$, whereas the delay
bound in \eqref{eq:signature} uses $\ell^i$. Separately within each
$(i,j,h,b)$, group the provisional grid points in half-open bins of
length $b/4$ in the cumulative length $\ell^i$ including its tail.
Merge each bin to a single label represented by its \emph{latest}
point in time. Use the price there extended to the terminal depth.
The sum of label scales cannot increase. From each of its witness
positions to the representative the $\ell^i$ length is at most
$(2a+1/4)b$, since $\ell^i\le\ell^j\le\widehat\ell^{\,j}$ up to the
first grid point. The extra merging does not require the radius
estimates at the new representative.

Let $Y_{ij}$ be the merged label weight before sampling, and $Z_{ij}$
the weight of the marks under consideration for this pair. Retain each
merged label independently with probability $1/U_j$. Each mark has
$U_j$ distinct witnessing rows, hence is hit with probability at least
$1-e^{-1}>1/2$. For each hit mark choose any one of its retained
labels. Use Lemma~\ref{lem:transfer} \emph{separately} for each
$(i,j)$, with the original $U_i$ witnesses at $x$, length $\ell^i$,
and the parameters from round $i$.
The label error at $x$ is at most
$(64+13\eps+2a+1/4)b<66b$. From birth to the representative the
length is at most $(D_i\eps+2a+1/4)b<H_i b$. This proves the support
condition and bounds the number of overlapping supports per row
and scale by $3+\lceil4H_i\rceil$, since all corresponding bin
representatives lie within the next $H_i b$ in the second length.
The earliest user and the common representative cover the entire
support, since the representative follows every user. Only the
individual hit probabilities enter the expectation. Hits for different
marks need not be independent. Taking expectations gives
\begin{equation}
                  Z_{ij}\le 2^{93}
             \left(\frac{8g_i}{U_i}W+\frac{Y_{ij}}{U_j}\right).
                                                                \label{eq:pairs}
\end{equation}
There are at most $g_i$ later rounds for fixed $i$. For the second
term use \eqref{eq:alllabels} at fixed $j$ before summing in $j$.

\paragraph{Conclusion.}
Combining \eqref{eq:mediumcost}, Proposition~\ref{prop:same} and
\eqref{eq:pairs} bounds the total marked weight of this group by
\[
 \begin{split}
 Z&\le \big[2^{126}+2^{205}+2^{93}(8+2^{127})\big]\,
                           W\sum_i g_i^3/U_i\\
  &\le 2^{222}\cdot564 W<2^{232}W .
 \end{split}
\]
By \eqref{eq:marks}, \eqref{eq:W} and \eqref{eq:discard}, the
unrestricted tree estimate is
\[
               S\le(2^{63+232}\cdot256+2^{27})M<2^{320}M
\]
for $M>0$. This proves \eqref{eq:main} and therefore
Theorem~\ref{th:main}. All counts and charges took place on the
given real prices. Random choices were used only to bound finite
sums of scales.

\paragraph{Formal verification.}
The accompanying Lean~4 sources prove Theorem~\ref{th:main}
as \texttt{EdgePrefix.main}. The statement
\texttt{EdgePrefix.original} uses explicit real signs and one-based
closed intervals. In both statements a single sign function precedes
all prefix, interval and coordinate quantifiers. The proof of
Lemma~\ref{lem:branch} is implemented in \texttt{Cube.branch}.
The terminal estimate for the selected labels used in the main
proof and the round construction are discharged by
\texttt{terminalClosed} and \texttt{roundClosed} in the namespace
\texttt{EdgePrefix.RealTree}. The theorem \texttt{EdgePrefix.sparseMain}
gives the explicit upper bound $3\Cstar$ in the original coordinates
of Corollary~\ref{cor:two}. These results use only propositional
extensionality, classical choice and quotient soundness as axioms.
The file \texttt{FiveClaims.lean} also gives the tree inequality,
the explicit one-sided optimum bound and its uniform version.
The scheduling arguments and the comparison in the appendix lie
outside these machine-checked claims. The proofs establish existence
and do not give a polynomial-time signing algorithm.

\section{Consequences for the scheduling relaxations}\label{s:applications}
We follow the models of \cite[Sections 2--4]{brs}. Jobs are released
over time on unrelated machines. A job is assigned to one machine,
where it can be preempted and resumed. Its flow time is completion
time minus release time. Machines have unit speed. We give existence
bounds, with no polynomial-time claim.

\subsection{Rounding fractional assignments}
Let $N\ge1$ jobs have fractional assignments $x_{ij}$ supported on
allowed machine--job pairs, with $\sum_i x_{ij}=1$ for every job $j$.
Each position has a processing time $p_{ij}$ and a row $r$ including
its machine index. A job has at most one position on a given machine.
Write $L_r>0$ for a bound on all times in that row.
Given one linear cost on the positions, an integral assignment within
the support exists with no greater cost and, in every row and every
closed interval of release times, absolute load error at most
$4\Cstar L_r$.

Indeed, approximate the probabilities for each job within the support
by multiples of $2^{-a}$, with individual errors at most $2^{-a}$,
by rounding down and then distributing the deficit. Reducing a
denominator $2^{k+1}$ to $2^k$, pair up the odd numerators within each
job. They are even in number. Each pair on rows $r,r'$ gives one edge
\[
                 \frac{p_{ij}}{2L_r}e_r-
                           \frac{p_{i'j}}{2L_{r'}}e_{r'} .
\]
Order pairs by release, with any fixed order at ties. Use the theorem
to add one to one numerator and subtract one from the other, with
orientation chosen by the signing. The numerators become even without
leaving the permitted range. Each release window gives a contiguous
block of pairs. Its load error in row $r$ in this step is at most
$2\Cstar\,2^{-k}L_r$. Reversing every sign preserves the absolute
bounds, so choose the orientation making the linear cost nonincreasing.
Sum the geometric series over $k\ge0$ and let $a$ tend to infinity.
A constant subsequence of integral assignments exists by finiteness.
The initial load error is at most $NL_r2^{-a}$, and the initial cost
error tends to zero. This proves the assertion.

\subsection{Maximum flow time and the reverse construction}
For a threshold $T$, the assignment relaxation forbids $p_{ij}>T$
and requires for each machine and every closed release window $[s,t]$
\begin{equation}
                    \sum_{j:\,s\le r_j\le t}p_{ij}x_{ij}
                                          \le t-s+T .           \label{eq:lp}
\end{equation}
A schedule with maximum flow time at most $T$ implies these constraints,
as all work in that window is processed in $[s,t+T]$. Jobs with a
zero-time option in the support may be assigned to it immediately and
removed. The case $T=0$ is then immediate. For $T>0$, use one row
per machine with $L_r=T$. Process each machine's assigned jobs in
release order as early as possible. From the start of the current
busy period through the release of a given job, \eqref{eq:lp} and
the load error give a flow time at most $(1+4\Cstar)T$, including
ties at the release instant.

For a fixed edge sequence define the signed one-sided optimum
\[
  g(v)=\min_{\varepsilon\in\{-1,1\}^n}
          \max_{\substack{1\le k\le l\le n\\1\le i\le m}}
          \sum_{t=k}^l\varepsilon_t(v_t)_i .
\]
The maximum is nonnegative since singleton windows are included
and each signed column has a nonnegative coordinate. Thus taking
positive parts gives the same optimum. Section~4 of
\cite{brs} uses $g(n,m)$ for the infimum of thresholds valid for
all such sequences of length $n$ in dimension $m$. Its displayed
index range in the cited version reads $1\le k<l\le m$.
As in the first version of this paper, we index windows by columns,
including singletons. This convention also covers every nonsingleton
window with valid column indices. The supplement's
\texttt{EdgePrefix.g\_iff} equates the fixed-sequence bound with
its signing formulation at every real threshold.
Let $G_*$ be the supremum of $g(v)$ over all edge sequences and
write $F_*=\sup_{I:\,0<T_{\rm LP}(I)<\infty}
\mathrm{OPT}(I)/T_{\rm LP}(I)$ for the multiplicative gap of
\eqref{eq:lp}. Then
\begin{equation}
                   1+G_*\le F_*\le1+2G_*\le1+4\Cstar .          \label{eq:twoway}
\end{equation}
For the middle inequality, following \cite[Theorem 14]{brs},
repeat the rounding without a cost, using
only the one-sided bound $G_*$ at each denominator. It gives a load
increase at most $2G_*T$.

For the first inequality use the construction of
\cite[Theorem 15]{brs}. At each integer time $t=1,\ldots,n$ release
one job with the two allowed times $2a_t,2c_t$ on its endpoints,
and one dedicated job per machine of length $1-a_t,1-c_t$ on those
endpoints and one elsewhere. There are exactly $n(m+1)$ jobs.
Splitting each special job in half gives unit load per machine per
release and is feasible at threshold one. For any split at least one
endpoint has load at least one. The singleton release constraint
therefore makes the LP optimum exactly one, also when $m=2$.
For integral choices the release loads are
$1+\varepsilon_t(v_t)_i$. For a fixed assignment the optimal maximum
flow time equals the largest window load on a machine minus the
difference of its endpoint times, maximized over windows. Necessity
follows from capacity. Sufficiency follows from the same release-order
busy-period argument. In this construction it suffices to consider
integer endpoints. A closed window $[k,l]$ has $l-k+1$ releases,
so subtracting the elapsed time $l-k$ leaves \emph{one plus} the
signed interval sum. The integral optimum is $1+g(v)$. This also
accounts for singleton windows. If only strictly positive rational
processing times are admitted, approximate the endpoint weights by
positive rationals in range. The optimum over finitely many signings
and windows is continuous. Common scaling also gives integral times
and releases. This proves \eqref{eq:twoway} as a statement about
suprema, without identifying the two finite size parameters.

\subsection{A one-way bound for total flow time}
For this part use integer release times and positive integer processing
times. Write $P=p_{\max}/p_{\min}$ on allowed positions.
For the time-indexed LP of \cite[pp.~4--5, (1)--(2)]{bk}, write
$y_{ijt}\ge0$ for work in slot $[t,t+1)$, only for $t\ge r_j$.
Excess service can be deleted, so take
\[
 \sum_{i,t} y_{ijt}/p_{ij}=1,\quad \sum_{j:r_j\le t} y_{ijt}\le1,\qquad
 F=\sum_{i,j,t}\left(\frac{t-r_j}{p_{ij}}+\frac12\right)y_{ijt}.
\]
It is a lower bound. In a schedule a job of size $p$ finishing at $c$
has mean service time at most $c-p/2$, and using the left slot
endpoints can only decrease its contribution.

Put $x_{ij}=\sum_t y_{ijt}/p_{ij}$ and $W_f=\sum_{ij} p_{ij}x_{ij}\le2F$.
Set $D_0=\max(p_{\min}, W_f/N^2)$ and $D_k=2^kD_0$. Class zero uses
sizes at most $D_0$, and class $k\ge1$ uses $(D_{k-1},D_k]$. A row is
a machine and size class, with bound $D_k$. Use cost $p_{ij}$, so
the integral assignment has total work $W_I\le W_f$. Summing the
classwise bounds through class $k$ gives a release-load increase at
most $8\Cstar D_k$ per machine per window.

Process smaller classes first, allowing preemption, and use release
order within a class without idling. Spread the LP work uniformly in
each slot. Let $V^I_{i,\le k}$ and $V^F_{i,\le k}$ be the two amounts
of released unfinished work in classes through $k$ on machine $i$.
When the integral amount is positive, compare from the beginning of
its current busy period for these classes. The integral schedule
devotes full capacity to this set, while the fractional one devotes
at most full capacity. The release bound yields
\[
                 V^I_{i,\le k}\le V^F_{i,\le k}+8\Cstar D_k .
\]
There is at most one partially processed job per class on the machine.
Every other unfinished job in class $k\ge1$ has more than $D_k/2$
remaining. Thus their total number, including the partial job,
is bounded by
\[
         (1+16\Cstar)\ind_{\{i\ \mathrm{busy}\}}+
                                      2V^F_{i,\le k}/D_k .
\]
The same holds at class zero if $D_0=p_{\min}$. Otherwise class zero
has highest priority and each such job finishes within $ND_0$ of
release, contributing in total at most $N^2D_0=W_f$.

The largest assigned class is at most
$\lceil\log_2(\min(W_f,p_{\max})/D_0)\rceil$, which bounds the number
of relevant classes by $O(1+\min\{\log N,\log P\})$.
The integral of the busy indicators summed over machines is $W_I$.
Summing the fractional terms over classes gives each remaining
fractional workload $R_{ij}(u)$ a coefficient at most $4/p_{ij}$.
Its integral satisfies
\[
   \sum_{ij}\int R_{ij}(u)/p_{ij}\,\dd u
      =\sum_{ijt}y_{ijt}(t-r_j+1/2)/p_{ij}\le F
\]
since $p_{ij}\ge1$. Integrating the number of unfinished jobs gives
the claimed $O(1+\min\{\log N,\log P\})$ gap upper bound.
We make no reverse claim for total flow time.

\clearpage
\appendix
\section{Shortest paths and the remaining visits}\label{s:joint}
We give the consequence of \eqref{eq:main} for a more restrictive way
of paying for the depths. In this appendix $m$ is the original number
of rows. Use all the profitable depths of Section~\ref{s:metric} with
$U_t=\max(A_1,A_2)\le4\min(A_1,A_2)$, before the two additional loss
tests. In each group $2h\le U_t<4h$ use the original normalized prices
$z_{it}$, $L=8h$, and the graph on rows with a timed edge for each
such depth. A depth $t$ is eligible if its two rows are connected by
edges in its group strictly later than $t$.

At each eligible $t$, fix a scalar $s_{tw}$ with $|s_{tw}|\le1/4$ at
every parent $w$ at depth $t-1$. For a price $x$ at any depth at
least $t$ define
\[
 \mathcal A_t(x)=\sum_{|w|=t-1}|y(w+)-y(w-)-s_{tw}(y(w+)+y(w-))|,
 \qquad y=P_t x .
\]
Write $\Delta_{ir}=z_{ir}-\pi z_{i,r+1}$ and
$B_u=\pi(z_{i_u,u}-z_{j_u,u})$. Give a later edge $u$ the price
\[
 \mathcal A_t(B_u)+
 \sum_{r=t}^{u-1}\ \sum_{i\in\{i_u,j_u\}}\mathcal A_t(\Delta_{ir}).
\]
Let $C_t$ be the shortest path cost between the two rows at $t$ in this
strict future graph. The bounds also hold if the scalars are optimized
for each $t$, using the same scalars for every summand of its path.

Choose any subset $I$ of eligible depths for payment by paths. Rebuild
the remaining visit lists separately for each group, row and bin $k$,
keeping the order. Use either of these bin rules and set $\lambda_t=h2^{-k}$:
\[
    2^{-k}<\n{q_t}/U_t\le2^{1-k},\qquad\text{or}\qquad
              4h2^{-k}<d_t\le8h2^{-k}.
\]
For consecutive visits $t,u$ in a remaining list for row $i$, pay
$\min(\n{z_{it}-P_t z_{iu}},\lambda_t)$. Write $W(I)$ for their sum.
One may omit ineligible depths from the lists as well. The original
graphs used to compute $C_t$ are unchanged.

\begin{proposition}\label{prop:paths}
For every $I$ with $C_t\le2d_t$ for $t\in I$, including $I=\varnothing$,
\begin{equation}
                  \sum_{t\in I}C_t+W(I)\le2S\le2^{321}M .   \label{eq:joint}
\end{equation}
If payment by paths is required at every eligible depth, the supremum
of $\sum_t C_t/M$ for $M>0$ grows as $\Theta(m)$.
\end{proposition}
\begin{proof}
For the first rule $\lambda_t<\n{q_t}/2\le(d_t+D_t)/2<23d_t/30$,
and for the second $\lambda_t<d_t/4$. Charge each gap to its earlier
visit, giving at most two payments per remaining depth. This proves
\eqref{eq:joint} on the same price array. In fact, if $C_t\le2\lambda_t$
for $t\in I$, the first bound improves to $23S/15$ or $S/2$,
respectively.

For the all-path upper bound, choose for each eligible $t$ a simple
path minimizing its latest edge time $u_t$. For any cut $r$, the
depths $t\le r<u_t$ in this group join separate components when edges
up to $r$ are inserted in reverse order. Indeed, edges in $(t,r]$
do not yet connect the two rows. Thus at most $m-1$ of these paths
are present at the cut. Each contains a given row at most once and
uses at most two edges incident to it. A later edge $u$ can also
be used at most $m-1$ times by taking $r=u-1$. We have
$\mathcal A_t(x)\le5\n x/4$ and $\n{B_u}\le8\n{q_u}\le184d_u/15$.
For the latter estimate multiply the endpoint difference by the larger
coefficient in \eqref{eq:local}, at least $1/4$. The resulting price
differs from $q_u$ by at most $L|\alpha_u-\beta_u|\le\n{q_u}$.
By the normalized variation bound in Section~\ref{s:metric},
\[
                    \sum_t C_t\le\tfrac54(m-1)
                          (256 M+184 S/15)=O(mM).
\]

For sharpness let $R\ge2$ be a power of two. Take a star with center
$0$, ordinary leaves $1,\ldots,R$ and an extra leaf $s$.
Start with one zero column. Make $R$ passes over the ordinary leaves
in order, inserting one contact with $s$ between successive passes.
Use $(e_0-e_j)/4$ for ordinary leaf $j$ and $(e_s-e_0)/4$ for $s$.
There are $R^2+R$ depths and $R+2$ rows.
At depth $t$ let $P,N$ be unit masses at the all-positive and
all-negative histories, and write $P',N'$ for the same points with the
last bit flipped. Normally the center and ordinary leaves have price
$P$ and the extra leaf has price $N$. At an ordinary contact only
the contacted leaf changes to $(1-1/R)P+P'/R$. At a contact with
$s$, the center takes $N$ and $s$ takes $N'$.

All contacts are in the group $h=1/8$, with $D_t=0$ and $B_t=0$.
The two values of $d_t$ are $1/(2R)$ and $1/2$. Consequently
\[
      S=R-1/2,\qquad
      M=(R+2)+6(R-1)+2(R^2-1)/R=9R-4-2/R .
\]
The three terms of $M$ pay for the terminal drop, the center's round
trips and the returns of $s$, and the ordinary leaf returns except
at the very last depth. Every simple future path is a single
repeated edge. The next repetition is cheapest by nonnegativity.
Between consecutive contacts with the same leaf the center contributes
two changes projecting to $\pm(P-N)$ at the earlier depth. Since
$t\ge2$, the two atoms have distinct parents. Each change costs at
least $3/2$, attained simultaneously. The leaf returns have zero
parent sums at the earlier depth and cost $2/R$ or $2$. Thus even with
optimal scalars
\[
           \sum_t C_t=R(R-1)(3+2/R)+(R-2)5=3R^2+4R-12 .
\]
Adding unused rows of zero price covers intermediate dimensions.
With ineligible visits kept, the center pays zero in each separate
bin, and all leaf gaps pay their caps. Thus $W(\varnothing)$ is
$(2R-3)/8$ or $(2R-3)/16$, respectively. This example concerns the
restricted accounting rule only.
\end{proof}

\clearpage
\section*{Research materials and contributions}
We independently proved the constant bound and formalized it in Lean~4
before learning of the concurrent work of Liu and Reis~\cite{lr}.
Their Theorem~1 gives an equivalent bound up to a constant factor.
Their Corollary~4 gives the same asymptotic scheduling bounds.
They use a continuous density for rounding (Appendix~A) and a fixed point
to handle unequal weights (Section~4.5). Our proof uses a finite
distribution in Lemma~3 and a tree inequality for arbitrary real prices.
We make no claim of priority.

\medskip\noindent
\credit{} directed the research, specified the problem and the
verification criteria, and takes responsibility for this paper.
ChatGPT assisted with the mathematical arguments, literature
comparisons, manuscript preparation and Lean formalization.
A separate AI system reviewed an earlier draft of the mathematical
argument.

\medskip\noindent
The supplement includes the Lean~4.34.1 sources, pinned dependency
information and a script for rebuilding the proof and auditing its
axioms. The paper and its source are licensed under CC BY 4.0.
The original verification code is licensed under Apache 2.0.

\medskip\noindent
\archiveinfo

\end{document}